\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi

\hypersetup{
  pdftitle={Independent blow-ups and the asymptotic spectrum of graphs},
  pdfauthor={Obinna Okechukwu},
  pdfsubject={Lexicographic products and zero-error communication},
  pdfkeywords={Shannon capacity, asymptotic spectrum, lexicographic product,
    fractional packing, graph homomorphism}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\bp}{\boxtimes}
\newcommand{\pre}{\preccurlyeq}
\newcommand{\SpecG}{\mathcal S}
\newcommand{\MinG}{\mathcal S_{\min}}
\newcommand{\EE}{\mathbb E}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\mbox{\texttt{arXiv:#1}}}}
\title{Independent blow-ups and the\\ asymptotic spectrum of graphs}
\author{Obinna Okechukwu}
\date{}

\begin{document}
\maketitle
\begin{abstract}
The asymptotic spectrum of graphs consists of the normalized monotone
graph invariants that add under disjoint union and multiply under the
strong product. Zuiddam showed that their pointwise minimum is the
Shannon capacity $\Theta$. We answer a question of Roberson, recorded by Fritz and also
raised by Vrana, by showing that spectral points need not multiply under
the lexicographic product. For nonempty graphs $F,G$, the supremum of
$f(F)f(H)/f(G\circ H)$ over spectral points $f$ and nonempty graphs $H$
is $\kappa(F)/\Theta(G)$, where $\kappa$ is the fractional packing number.
Edgeless inner graphs suffice to approach the supremum. Thus $f(G\circ
H)=f(G)f(H)$ for every $f$ and $H$ precisely when
$\Theta(G)=\kappa(G)$. The pentagon gives a strict inequality and, by
an observation of Fritz, rules out density of his construction from
linear-like semiring families. Randomly selecting one vertex from each
fibre in each coordinate separates graphs whose powers have equal
independence numbers after strong multiplication by any graph.
We determine the cost in noiseless bits of preserving all zero-error
distinctions and prove that every pointwise minimal spectral point
is multiplicative under the lexicographic product.
\end{abstract}

\noindent\textbf{Keywords.} Shannon capacity, asymptotic spectrum,
lexicographic product.

\medskip
\noindent\textbf{2020 Mathematics Subject Classification.}
Primary 05C76. Secondary 05C69, 94A24.

\section{Introduction}

Does every point $f$ of the asymptotic spectrum of graphs satisfy
\begin{equation}\label{eq:question}
                 f(G\circ H)=f(G)f(H)
\end{equation}
for the lexicographic product? In 2019 Fritz recorded this question
of David Roberson \cite[Problem~6.10]{Fritz}, and Vrana raised it in
his study of probabilistic refinements \cite[Section~4.4]{Vrana}.
Vrana noted that all examples then known satisfied the identity.
We use confusability graphs. An edge means that two distinct channel
inputs can give a common output. In $G\circ H$ the outer graph is $G$.
Each vertex of $G$ is replaced by a copy of $H$, with every possible
edge between copies over adjacent vertices. We show that
\eqref{eq:question} can fail even when $H$ is edgeless.

Give the sender a choice of $m$ tags for each input of $G$. If the receiver always learns
the tag, inputs with different tags are distinguishable. The graph is the
disjoint union $mG$ of $m$ copies of $G$, or equivalently the strong
product $G\bp I_m$ with the edgeless graph $I_m$ on $m$ vertices. If
different tags distinguish inputs only over the \emph{same} vertex,
the graph is the independent blow-up
\[
                         B_m(G)=G\circ I_m .
\]
Figure~\ref{fig:tags} shows the change for a pentagon. Both graphs
allow exactly $m\alpha(G)$ messages in one use, where $\alpha$ is the
independence number. The equality persists for arbitrarily many uses,
even with a second channel operating in parallel.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small]
\foreach \panel/\shift in {0/0,1/6.4}{
  \begin{scope}[xshift=\shift cm]
  \foreach \i in {0,...,4}{
    \coordinate (u\i) at (90+72*\i:.82);
    \coordinate (v\i) at (90+72*\i:1.40);
  }
  \foreach \i [evaluate=\i as \j using {int(mod(\i+1,5))}] in {0,...,4}{
    \ifnum\panel=1
      \draw[black!60,line width=.55pt] (u\i)--(v\j) (v\i)--(u\j);
    \fi
    \draw[line width=.8pt] (u\i)--(u\j) (v\i)--(v\j);
  }
  \foreach \i in {0,...,4}{
    \fill (u\i) circle (2.2pt);
    \draw[fill=white,line width=.8pt] (v\i) circle (2.3pt);
  }
  \ifnum\panel=0
    \node at (0,-1.59) {$2C_5=C_5\bp I_2$};
  \else
    \node at (0,-1.59) {$B_2(C_5)=C_5\circ I_2$};
  \fi
  \end{scope}
}
\end{tikzpicture}
\caption{The two tags are shown by filled and open vertices. On the
right, adjacent outer letters remain confusable even with different
tags. The two vertices on each radius are still distinguishable.}
\label{fig:tags}
\end{figure}

The largest zero-error code in $n$ independent uses of $G$ has size
$\alpha(G^n)$, where powers are strong powers. Shannon's capacity
\cite{Shannon}, in alphabet units, is
\[
                   \Theta(G)=\sup_{n\ge1}\alpha(G^n)^{1/n}.
\]
A spectral point is a nonnegative graph invariant, normalized to one
on a single vertex, additive under disjoint union, multiplicative under
the strong product, and monotone under maps preserving distinguishable
pairs. Write $\SpecG$ for the set of these points. By Zuiddam's
duality theorem \cite[Theorem~1.1]{Zuiddam},
$\Theta(G)=\min_{f\in\SpecG}f(G)$. At the other extreme lies the
fractional packing number $\kappa(G)$, the maximum total nonnegative
vertex weight subject to weight at most one on each clique.

Every edge of $G\bp H$ is an edge of $G\circ H$. Hence
$f(G\circ H)\le f(G)f(H)$. To measure the possible loss one can
divide the right side by the left. Allowing a different graph $F$
in the numerator separates the two roles of the outer graph.

\begin{theorem}\label{thm:ratio}
For all nonempty finite graphs $F$ and $G$,
\[
 \lim_{m\to\infty}\max_{f\in\SpecG}\frac{m f(F)}{f(B_m(G))}
 =\sup_{\substack{f\in\SpecG\\H\ne\varnothing}}
       \frac{f(F)f(H)}{f(G\circ H)}
 =\frac{\kappa(F)}{\Theta(G)} .
\]
\end{theorem}

Each quotient uses a single spectral point. If $f_m$ attains the
maximum at $m$, then $f_m(F)\to\kappa(F)$ and
$f_m(B_m(G))/m\to\Theta(G)$. Indeed, these terms are bounded above
by $\kappa(F)$ and below by $\Theta(G)$, respectively
(Section~\ref{sec:basics}), and their quotient tends to the quotient
of the bounds. The point may vary with $m$.

\begin{corollary}\label{cor:criterion}
For a nonempty graph $G$, equality \eqref{eq:question} holds for every
$f\in\SpecG$ and every graph $H$ if and only if $\Theta(G)=\kappa(G)$.
For $G=C_5$ the supremum in Theorem~\ref{thm:ratio} with $F=G$ is $\sqrt5/2$.
\end{corollary}

Every odd cycle of length at least five gives a counterexample, by
the Lov\'asz bound. For $C_5$ we give a finite witness with
$m=2^{24}$ and a smaller one with $m=2^{22}$. The graphs are explicit.
The separating point is obtained by compactness. Once chosen, a single
point gives unbounded ratios as the outer and inner graphs vary.

Fritz constructed spectral points from linear-like semiring families
\cite[Theorem~4.15]{Fritz}. He observed immediately after Problem~6.10
that a negative answer to Roberson's question would also answer both
parts of his Problem~6.1.

\begin{corollary}\label{cor:fritz}
The spectral points obtained from linear-like semiring families by
Fritz's fractional construction are not dense in $\SpecG$ for pointwise
convergence. In particular the construction does not give every point.
\end{corollary}

Which points must satisfy \eqref{eq:question}? Call $f$ \emph{minimal} if the only
$g\in\SpecG$ with $g(X)\le f(X)$ for every graph $X$ is $f$ itself.
Every spectral point dominates a minimal point. Kripner, Rozho\v n, \v
S\'amal, \v Sindel\'a\v r and Z\'ame\v cn\'ik
\cite{Delay} proved that $X\circ Y$ and $X\bp Y$ have the same
capacity even in strong product with any auxiliary graph. We show
that such tests recover exactly the comparisons valid at all minimal
points (Proposition~\ref{prop:aux}). This turns their capacity
identity into a statement about individual points.

\begin{theorem}\label{thm:minimal}
For each $f\in\SpecG$ there exists $g\in\SpecG$ such that
\[
                 g(X\bp Y)\le f(X\circ Y)
                 \qquad\text{for all graphs }X,Y .
\]
Every minimal point satisfies \eqref{eq:question} for all $G,H$.
\end{theorem}

The extra edges in Figure~\ref{fig:tags} have a communication cost. Write
$E(X,Y)$ for the asymptotic number of extra noiseless bits
per letter needed to preserve all distinctions of $X$ using one copy
of $Y$ per input letter. Section~\ref{sec:rate} gives the block
definition.

\begin{theorem}\label{thm:rate}
For every nonempty graph $G$,
\[
          \lim_{m\to\infty}E(mG,B_m(G))
                 =\log_2\frac{\kappa(G)}{\Theta(G)} .
\]
The reverse simulation needs no extra bits at any block length.
\end{theorem}

There is a difference between testing all spectral points and
testing them one at a time. For a fixed $G$ with $\Theta(G)<\kappa(G)$,
Proposition~\ref{prop:pointwise} gives a sequence of simulation
problems for which each point separately gives a lower bound tending
to zero. The optimal rate still tends to the positive value in
Theorem~\ref{thm:rate}.

\subsection*{The role of random tags}
Consider a map from copies of $F^n$ into copies of $B_m(G)^n$
preserving distinguishable pairs. It may identify many source words.
We follow the mass of a fractional packing through the map.
Each target word receives at most one unit of mass because
its inverse image is a clique. In $B_m(G)^n$, choose one uniform tag for each vertex of $G$
in each coordinate, all choices independent. The surviving
words induce a copy of $G^n$. Condition on retaining a source word $x$. If the image of $y$ is
confusable with that of $x$ and their outer words differ in $j$ positions,
then $y$ survives with probability $m^{-j}$. This is useful only with some
control on how many such words
carry mass. Counting possible images alone loses a factor $m$ for each
changed letter, exactly cancelling the gain. We combine that count with a
bound on a source neighborhood.

To quantify the gain, sum the $p$th powers of the conditional
probabilities for $p>1$. Each changed coordinate now contributes
$m^{1-p}$ for the choice of tag. H\"older's inequality and the
source bound bring us back to the first power. This controls the
expected weight of confusable pairs, which in turn gives a lower
bound on $\alpha(G^n)$. A map using too few copies of the target
would force $\alpha(G^n)>\Theta(G)^n$.
Spectral duality turns this obstruction to maps into the existence
of a point with a large ratio.

Sections~\ref{sec:basics} and~\ref{sec:counts} give the comparison
principle and the obstruction from independence numbers.
Section~\ref{sec:sampling} proves the sampling estimate, and
Section~\ref{sec:limit} applies it with a reusable auxiliary graph.
Section~\ref{sec:pentagon} gives the finite inequalities and the
consequence for Fritz's construction. After the coding application,
Section~\ref{sec:minimal} relates minimal points to capacities in the
presence of an auxiliary graph. The appendix proves the form of
spectral duality used here.

\section{Preliminaries}\label{sec:basics}

\subsection{Products and comparisons}
Graphs are finite and simple unless stated otherwise. We identify
isomorphic graphs, write $\abs X$ for the order of $X$, and denote
the one-vertex graph by $1$. Write $x\sim_X x'$ if $x=x'$ or
$xx'\in E(X)$. Such letters are \emph{confusable}. A pair with
$x\not\sim_X x'$ is \emph{distinguishable}. Write $X\pre Y$ if a map
$\phi:V(X)\to V(Y)$ satisfies
\[
       x\not\sim_X x' \ \Longrightarrow\
                     \phi(x)\not\sim_Y\phi(x').
\]
Such a map is a cohomomorphism. Equivalently, it is a graph
homomorphism $\overline X\to\overline Y$ between complements, where a
homomorphism preserves edges. A cohomomorphism is injective on each
independent set. In particular $\alpha$ is monotone for $\pre$.

Use $+$ for disjoint union. Both products below have vertex set
$V(G)\times V(H)$. In $G\bp H$ two letters are confusable if and only
if both coordinate pairs are confusable. In the lexicographic product,
\[
 (x,u)\sim_{G\circ H}(x',u')
 \quad\Longleftrightarrow\quad
 xx'\in E(G)\ \text{ or }\ (x=x'\text{ and }u\sim_H u').
\]
The strong product is commutative and associative up to isomorphism,
distributes over $+$, and has unit $1$. We set $G^0=1$. Maps witnessing
$\pre$ act on separate summands or separate coordinates, so addition
and strong multiplication preserve $\pre$. For $X\ne\varnothing$,
\begin{equation}\label{eq:size}
                        1\pre X\pre I_{\abs X}.
\end{equation}
One can select any vertex for the first map and use distinct labels
for the second.

For a nonempty $G$ the supremum defining $\Theta(G)$ is also a
limit. Fix $k\ge1$ and write $n=qk+r$ with $0\le r<k$. Concatenating
$q$ independent codewords of length $k$ and appending a fixed suffix
gives $\alpha(G^n)\ge\alpha(G^k)^q$. Hence the lower limit of the
$n$th roots is at least $\alpha(G^k)^{1/k}$ for every $k$.

For comparison with Fritz \cite[Definitions~2.2 and~3.1]{Fritz}, let
$A=\overline G$ and $B=\overline H$. His sum adds all cross edges,
and his disjunctive product places an edge whenever either coordinate
is an edge. The table gives the result of complementing each operation.
In particular the order of the factors stays the same.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Confusability convention & Fritz's convention on complements\\
\midrule
$G\pre H$ & $A\to B$ (homomorphism)\\
$G+H$ & $A+B$ (join)\\
$G\bp H$ & $A*B$ (disjunctive product)\\
$G\circ H$ & $A\ltimes B$ (lexicographic product)\\
$B_m(G)=G\circ I_m$ & $A\ltimes K_m$ ($K_m$ complete)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Spectral duality}
A spectral point satisfies $f(1)=1$, $f(X+Y)=f(X)+f(Y)$ and
$f(X\bp Y)=f(X)f(Y)$, with $f(X)\le f(Y)$ whenever $X\pre Y$.
In particular $f(\varnothing)=0$, $f(I_m)=m$, and
$1\le f(X)\le\abs X$ for nonempty $X$. There are only countably many
finite graph types. The defining conditions are closed in the product
of these compact coordinate intervals, so $\SpecG$ is compact by a
diagonal subsequence argument.

For nonempty $U,V,Z$, a comparison $b(U\bp Z)\pre a(V\bp Z)$
certifies $f(U)/f(V)\le a/b$ for every spectral point, since $f(Z)$
cancels. Allowing the same auxiliary factor on both sides makes these
certificates sharp in the limit. It also allows a comparison to be
used repeatedly while paying only once for $Z$.

\begin{theorem}[Spectral duality]\label{thm:duality}
For nonempty $U,V$, the spectrum is nonempty and
\begin{align}
 \rho(U,V)&:=\max_{f\in\SpecG}\frac{f(U)}{f(V)}
  =\inf\left\{\frac ab:
     b(U\bp Z)\pre a(V\bp Z),\ Z\ne\varnothing\right\},
       \label{eq:catalyst}\\
 \Theta(U)&=\min_{f\in\SpecG} f(U). \label{eq:capacity}
\end{align}
The infimum ranges over positive integers $a,b$ and finite graphs $Z$.
\end{theorem}

Zuiddam \cite[Theorem~1.1]{Zuiddam} obtained \eqref{eq:capacity}
from Strassen's duality \cite{Strassen}. The scaling formula
\eqref{eq:catalyst} is a specialization of Fritz
\cite[Corollary~2.18(a),(c)]{Positiv}. Indeed, the natural numbers
embed in order since $I_i\pre I_j$ exactly when $i\le j$, and
\eqref{eq:size} gives the required bounds for a Strassen preorder.
For $a/b>\rho(U,V)$ apply the corollary to $aV,bU$. For each
$\varepsilon>0$ it gives positive integers $k,l$ and a nonempty $Z$
with $kb(U\bp Z)\pre la(V\bp Z)$ and $l/k\le1+\varepsilon$.
Thus the infimum in \eqref{eq:catalyst} is at most
$(1+\varepsilon)a/b$. Let $\varepsilon\downarrow0$ and
$a/b\downarrow\rho(U,V)$.
Appendix~\ref{sec:duality} proves both formulas directly.

\subsection{The two bounds}
The linear program dual to fractional clique covering assigns weights
to vertices. Its optimum is the fractional packing number
\[
 \kappa(X)=\max\left\{\sum_{x\in V(X)}w_x:
        w_x\ge0,\quad \sum_{x\in C}w_x\le1
                         \text{ for every clique } C\text{ of }X\right\}.
\]
Singleton constraints give compactness. Indicators of independent sets
are feasible, so $\alpha(X)\le\kappa(X)$. We include the argument
for the largest spectral point \cite[Section~5.2.1]{Zuiddam}.

\begin{lemma}\label{lem:packing}
The function $\kappa$ belongs to $\SpecG$. Every $f\in\SpecG$ satisfies
$f(X)\le\kappa(X)$ for all $X$.
\end{lemma}
\begin{proof}
Normalization and additivity follow from the clique constraints.
Pushing weights forward along a cohomomorphism preserves feasibility
since the inverse image of a clique is a clique. Product weights are
feasible on $X\bp Y$ since a clique projects to a clique in each
factor. Conversely, for feasible $w$ on $X\bp Y$ and a clique $C$ in
$X$, the weights $y\mapsto\sum_{x\in C}w_{x,y}$ are feasible on $Y$
by testing on $C\times C'$ for cliques $C'$ of $Y$. Thus for nonempty
$Y$ the weights $x\mapsto\sum_y w_{x,y}/\kappa(Y)$ are feasible on
$X$. This proves multiplicativity, the empty case being immediate.

Suppose $X$ is nonempty. In any induced subgraph on $s>0$ vertices
of $X^n$ a largest clique has size at least $s/\kappa(X)^n$. Indeed,
putting the reciprocal of its size on these $s$ vertices and zero
elsewhere gives a feasible packing. Successively remove largest cliques.
After $k$ steps the number left is at most
$\abs X^n(1-1/\kappa(X)^n)^k\le\abs X^n\exp(-k/\kappa(X)^n)$.
Taking $k=\lfloor n\kappa(X)^n\ln\abs X\rfloor+1$ leaves fewer than
one vertex. Mapping each removed clique to its own vertex of $I_k$
gives
\[
              f(X)^n\le k\le\kappa(X)^n(1+n\ln\abs X).
\]
Take $n$th roots and let $n$ tend to infinity.
\end{proof}

\begin{lemma}\label{lem:sandwich}
For all graphs $G,H$ and every $f\in\SpecG$,
\begin{equation}\label{eq:sandwich}
             \Theta(G)f(H)\le f(G\circ H)\le f(G)f(H).
\end{equation}
\end{lemma}
\begin{proof}
Above any independent set of $a$ outer words in $G^n$, the induced
graph in $(G\circ H)^n$ is $aH^n$. Two different outer words have a
distinguishing coordinate regardless of the inner letters. Hence
$f(G\circ H)^n\ge\alpha(G^n)f(H)^n$. Take roots and the supremum in
$n$. For the upper bound, the identity gives $G\circ H\pre G\bp H$,
as in \cite[Section~4.4]{Vrana}.
\end{proof}

\section{What independence numbers detect}\label{sec:counts}

The inequality $B_m(G)\pre mG$ holds by the identity on tagged
vertices. To rule out a reverse comparison, one might multiply both
graphs by $Y$ and compare independence numbers. Even choosing a new
$Y$ for every block length cannot give a strict inequality.

\begin{proposition}\label{prop:counts}
For every $G,Y$ and all positive integers $m,n$,
\begin{equation}\label{eq:counts}
 \alpha\bigl(B_m(G)^n\bp Y\bigr)
   =m^n\alpha(G^n\bp Y)
   =\alpha\bigl((mG)^n\bp Y\bigr).
\end{equation}
\end{proposition}
\begin{proof}
Partition the first graph by the entire tag word. Each of the $m^n$
parts induces a copy of $G^n\bp Y$, proving the upper bound. Conversely,
extend each member of a maximum independent set in $G^n\bp Y$ by all
$m^n$ tag words. Distinct original members retain a distinguishing
coordinate. Two extensions of the same member have different tags somewhere
above the same outer letter. Thus the extensions form an
independent set. The last graph is the disjoint union of $m^n$ copies
of $G^n\bp Y$.
\end{proof}

For nonempty $U,V$ the relative fractional independence number of
Alipour, Gohari and Taziki \cite[eq.~(12) and Section~6]{AGT} is
\[
        \alpha^*(U\mid V)
           =\sup_{Y\ne\varnothing}
               \frac{\alpha(U\bp Y)}{\alpha(V\bp Y)} .
\]
For the two powers in \eqref{eq:counts} it equals one in both
directions when $G$ is nonempty. Taking $Y=Z^n$ and then roots and
suprema also gives
\[
       \Theta(B_m(G)\bp Z)=m\Theta(G\bp Z)=\Theta((mG)\bp Z).
\]
The equality concerns maximum sizes. For instance the graphs in
Figure~\ref{fig:tags} have $10$ and $20$ edges, respectively, so they
have $35$ and $25$ independent pairs. A cohomomorphism must preserve
the distinguishable pairs of \emph{all} words at once. We use this
requirement even on words outside a chosen code.

\section{Sampling a copy of a strong power}\label{sec:sampling}

Fix nonempty graphs $F,G$, a positive integer $m$, and a nonzero
feasible packing $w$ of $F$. Write $N_F[x]=\{y:y\sim_F x\}$ for a
closed neighborhood. Set
\[
 W=\sum_x w_x,\qquad D=\max_x\sum_{y\in N_F[x]}w_y,\qquad
 d=\max_{v\in V(G)}\bigl(\abs{N_G[v]}-1\bigr).
\]
For $p>1$ put
\begin{equation}\label{eq:loss}
                 L_p=D^{1-1/p}(1+d\,m^{1-p})^{1/p}.
\end{equation}
Here $D$ refers to the source and $d$ to the target. Taking $m$
large and then $p$ close to one will make both factors close to one.

\begin{lemma}[Sampling]\label{lem:sample}
Let $s,t,n$ be positive integers. For every $p>1$,
\begin{equation}\label{eq:sample}
 sF^n\pre t B_m(G)^n
 \quad\Longrightarrow\quad
 s(W/m)^n\le t\,\alpha(G^n)L_p^n .
\end{equation}
\end{lemma}

The left side of the bound is the expected weight retained when we
sample one copy of $G^n$ in each target summand. To compare this weight
with an independence number, we must control the weight received at
pairs of confusable vertices, including pairs that coincide. The
quadratic estimate we use is the Motzkin--Straus inequality
\cite[Theorem~1]{MS} on the complement. We give its short proof to
specify how repeated images are counted.

\begin{lemma}\label{lem:quadratic}
Let $J$ be a finite graph with nonnegative vertex weights $b_v$. Put
\[
              M=\sum_v b_v,\qquad
              Q=\sum_v b_v\sum_{u\in N_J[v]} b_u .
\]
Then $M^2\le\alpha(J)Q$.
\end{lemma}
\begin{proof}
If adjacent vertices $u,v$ both have positive weight, keep $b_u+b_v$
fixed. Terms involving only these two vertices contribute
$(b_u+b_v)^2$ to $Q$. The rest is affine in $b_u$ with this sum
fixed, so moving all their weight to one of them does not increase
$Q$ for a suitable choice of endpoint. Each move reduces the support.
On the resulting independent support $Q$ is a sum of at most
$\alpha(J)$ squares, with weights still summing to $M$. Apply
Cauchy--Schwarz.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:sample}]
Fix a map $\phi$ witnessing $sF^n\pre tB_m(G)^n$. Give every source word
$x=(x_1,\ldots,x_n)$ in each copy the mass
$\mu(x)=\prod_{i=1}^n w_{x_i}$. We suppress the copy index in $x$
but include it in all sums. Every source clique lies in one copy and
has mass at most one, by the product packing argument of
Lemma~\ref{lem:packing}. In particular
\begin{equation}\label{eq:two-masses}
 \sum_{\phi(y)=v}\mu(y)\le1,\qquad
 \sum_{y\sim_{sF^n} x}\mu(y)
       =\prod_{i=1}^n\sum_{z\in N_F[x_i]}w_z\le D^n .
\end{equation}
The first bound uses that two words with a common image must be
confusable.

\medskip
\noindent\emph{Step 1. Choose the tags.}
Write an image as $(h;(v_1,a_1),\ldots,(v_n,a_n))$, with copy
$h\in\{1,\ldots,t\}$, outer letters $v_i\in V(G)$ and tags
$a_i\in\{1,\ldots,m\}$. Independently for every triple $(h,i,v)$,
choose a uniform tag $T_{h,i,v}$. Keep exactly the target words with
$a_i=T_{h,i,v_i}$ for all $i$. On these words equality of outer
letters in a coordinate within one copy forces equality of tags.
Thus deleting the tags identifies the induced graph $J$ with $tG^n$.
We keep selected vertices even when they have no preimage.

\medskip
\noindent\emph{Step 2. Compute the retained mass.}
Let $R_x$ be the event that $\phi(x)$ is kept. Each word prescribes
$n$ independent tags, even when it repeats an outer letter. With
$\mathbf 1_{R_x}$ denoting the event indicator, the total retained
mass satisfies
\begin{equation}\label{eq:mean}
          M=\sum_x\mu(x)\mathbf 1_{R_x},\qquad
          \EE M=m^{-n}\sum_x\mu(x)=s(W/m)^n .
\end{equation}

\medskip
\noindent\emph{Step 3. Bound the mass that stays confusable.}
For a source word $x$ set
\[
 C_x=\{y:\phi(y)\sim_{tB_m(G)^n}\phi(x)\}.
\]
The defining implication for $\phi$, read contrapositively, puts
$C_x$ inside the closed source neighborhood of $x$. For $y\in C_x$
let $j_x(y)$ count the coordinates where the outer letters of the two
images differ. The images lie in the same copy. Wherever the outer
letters agree, confusability forces the tags to agree. In each of the
remaining coordinates the choice required by $\phi(y)$ is still
uniform and independent after conditioning on $R_x$. Consequently
\begin{equation}\label{eq:conditional}
                \Pr(R_y\mid R_x)=m^{-j_x(y)} .
\end{equation}
The joint probability is $m^{-n-j_x(y)}$. Figure~\ref{fig:sample}
displays the two kinds of coordinates.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,x=1.85cm,y=.62cm]
\node[anchor=east] at (-.48,1.15) {coordinate};
\node[anchor=east] at (-.48,0) {$\phi(x)$};
\node[anchor=east] at (-.48,-1.45) {$\phi(y)$};
\node[anchor=east] at (-.48,-2.65) {conditional factor};
\foreach \i/\u/\a/\v/\b in {0/a/2/a/2,1/b/3/c/1,2/a/1/a/1,3/c/1/b/1,4/b/2/b/2}{
 \node at (\i,1.15) {\the\numexpr\i+1\relax};
 \ifnum\i=1\relax
   \draw[densely dashed] (\i,-.39)--(\i,-1.06);
   \node at (\i,-2.65) {$1/m$};
 \else\ifnum\i=3\relax
   \draw[densely dashed] (\i,-.39)--(\i,-1.06);
   \node at (\i,-2.65) {$1/m$};
 \else
   \fill[black!8] (\i-.36,.43) rectangle (\i+.36,-1.88);
   \draw (\i,-.39)--(\i,-1.06);
   \node at (\i,-2.65) {$1$};
 \fi\fi
 \node at (\i,0) {$(\u,\a)$};
 \node at (\i,-1.45) {$(\v,\b)$};
}
\end{tikzpicture}
\caption{Two confusable images in the same copy, with $bc\in E(G)$
and $m\ge3$. The shaded columns reuse the choice fixed by $R_x$.
Columns 2 and 4 need fresh choices, even though the numerical tags
in column 4 agree. The conditional probability is $m^{-2}$.}
\label{fig:sample}
\end{figure}

There are at most $\binom nj(dm)^j$ possible images with $j_x(y)=j$.
Choose the changed positions and, in each, a neighbor of the old
letter and any one of $m$ tags. Summing the probabilities in \eqref{eq:conditional} with this
bound would give $(1+d)^n$. For their $p$th powers,
the first inequality of \eqref{eq:two-masses} gives instead
\begin{align}
 \sum_{y\in C_x}\mu(y)m^{-p j_x(y)}
 &\le \sum_{j=0}^n\binom nj (dm)^j m^{-pj}
   =(1+d\,m^{1-p})^n .\label{eq:shell}
\end{align}
H\"older's inequality interpolates this estimate with the source
bound. Using the weights $\mu(y)$ gives
\begin{align*}
 \sum_{y\in C_x}\mu(y)\Pr(R_y\mid R_x)
 &\le \left(\sum_{y\in C_x}\mu(y)\right)^{1-1/p}
        \left(\sum_{y\in C_x}\mu(y)m^{-p j_x(y)}\right)^{1/p}\\
 &\le (D^n)^{1-1/p}(1+d\,m^{1-p})^{n/p}=L_p^n ,
\end{align*}
using the neighborhood bound in \eqref{eq:two-masses} and
\eqref{eq:shell}.

\medskip
\noindent\emph{Step 4. Extract an independent set.}
Give $v\in V(J)$ the weight $b_v=\sum_{\phi(x)=v}\mu(x)$ and
form $Q$ as in Lemma~\ref{lem:quadratic}. Expanding in ordered
source pairs, including pairs with identical images, yields
\begin{align*}
 \EE Q
 &=\sum_x\mu(x)\Pr(R_x)
           \sum_{y\in C_x}\mu(y)\Pr(R_y\mid R_x)\\
 &\le L_p^n\EE M .
\end{align*}
We need no independence among the events $R_y$ conditional on $R_x$.
Lemma~\ref{lem:quadratic} holds for every choice of tags with the
same $\alpha(J)=t\alpha(G^n)$. Hence
\[
  (\EE M)^2\le\EE[M^2]\le t\alpha(G^n)\EE Q
                      \le t\alpha(G^n)L_p^n\EE M.
\]
Divide by the positive expectation in \eqref{eq:mean}.
\end{proof}

\section{From comparisons to the exact ratio}\label{sec:limit}

A direct application of the sampling lemma to a single comparison
with an auxiliary graph would leave a factor depending on its order.
There is no bound on that order in \eqref{eq:catalyst}. The point of
using the same auxiliary graph on both sides is that its output can
serve as the input to the next use of the map.

\begin{lemma}\label{lem:reuse}
Suppose $Z$ is nonempty and $b(U\bp Z)\pre a(V\bp Z)$ for positive
integers $a,b$. For every positive integer $n$,
\begin{equation}\label{eq:reuse}
      b^n U^n\pre b^n(U^n\bp Z)
      \pre a^n(V^n\bp Z)\pre \abs Z a^n V^n .
\end{equation}
\end{lemma}
\begin{proof}
After $i$ uses the graph is
\[
        a^i b^{n-i}\bigl(U^{n-i}\bp V^i\bp Z\bigr),
                      \qquad 0\le i\le n .
\]
For $i<n$, group the copies in sets of $b$ and apply the given
comparison to one $U$ factor and $Z$ in each group, leaving all other
coordinates unchanged. Distributivity gives exactly the expression
for $i+1$. The two outer comparisons in \eqref{eq:reuse} are
\eqref{eq:size} applied to $Z$.
\end{proof}

\begin{proposition}\label{prop:finite}
For nonempty $F,G$, let $w$ attain $\kappa(F)$ and define $D,d,L_p$
as in Section~\ref{sec:sampling}. For every $m\ge1$ and $p>1$,
\begin{equation}\label{eq:finite}
 \frac{\kappa(F)}{\Theta(G)L_p}
 \ \le\ R_m(F,G):=\max_{f\in\SpecG}\frac{m f(F)}{f(B_m(G))}
 \ \le\ \frac{\kappa(F)}{\Theta(G)} .
\end{equation}
\end{proposition}
\begin{proof}
Fix any comparison $b(F\bp Z)\pre a(B_m(G)\bp Z)$ in
\eqref{eq:catalyst}. Apply the sampling bound \eqref{eq:sample} to the endpoints
of \eqref{eq:reuse} with $s=b^n$ and $t=\abs Z a^n$. This gives
\[
 b^n\left(\frac{\kappa(F)}m\right)^n
       \le \abs Z a^n\alpha(G^n)L_p^n .
\]
After taking roots we have
\[
       \frac{\kappa(F)}{\Theta(G)L_p}
              \le m\frac ab\,\abs Z^{1/n}.
\]
Here $m,p,a,b,Z$ are fixed as $n\to\infty$. Thus the left side is
at most $ma/b$ for every such comparison. Taking the infimum gives
the lower bound by Theorem~\ref{thm:duality}. The upper bound follows
from Lemmas~\ref{lem:packing} and~\ref{lem:sandwich} with $H=I_m$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ratio}]
The three limiting operations, starting in
Proposition~\ref{prop:finite}, are in the order
\[
          n\longrightarrow\infty,\qquad
          m\longrightarrow\infty,\qquad
          p\downarrow1 .
\]
In particular $Z$ can depend on $m$. For fixed $p>1$ the target
factor $(1+d\,m^{1-p})^{1/p}$ tends to one. The weight $w$ and the
positive number $D$ are independent of $m,p$, so
\[
 \liminf_{m\to\infty}R_m(F,G)
       \ge \frac{\kappa(F)}{\Theta(G)D^{1-1/p}}
       \ \longrightarrow\ \frac{\kappa(F)}{\Theta(G)}
                  \quad(p\downarrow1).
\]
For arbitrary nonempty $H$, Lemmas~\ref{lem:packing}
and~\ref{lem:sandwich} give
\[
           \frac{f(F)f(H)}{f(G\circ H)}
           \le\frac{f(F)}{\Theta(G)}
           \le\frac{\kappa(F)}{\Theta(G)} .
\]
Since $I_m$ is an admissible $H$ for each $m$, these bounds give both
equalities.
\end{proof}

\section{The pentagon and Fritz's construction}\label{sec:pentagon}

\subsection{Which outer graphs give equality?}
By Lemma~\ref{lem:sandwich}, the ratio in Theorem~\ref{thm:ratio}
with $F=G$ is always at least one. Thus every ratio is one precisely
when $\kappa(G)=\Theta(G)$. The empty inner graph gives equality
automatically. To complete Corollary~\ref{cor:criterion} we compute
the two quantities for the pentagon.

\begin{proof}[Proof of the cycle assertion in Corollary~\ref{cor:criterion}]
For odd $r\ge5$, half a unit at each vertex of $C_r$ gives a feasible
packing. Summing the $r$ edge inequalities proves $\kappa(C_r)=r/2$.
We recall the argument for the Lov\'asz bound
\cite[Theorems~1 and~2, Corollary~5]{Lovasz}. For any graph $X$,
assign unit vectors $u_x$ orthogonal on distinguishable pairs and
choose a unit vector $h$. If $\abs{\langle h,u_x\rangle}^2\ge1/t$
for every $x$, the tensor products over an independent set in $X^n$
are orthonormal and have squared overlaps at least $t^{-n}$ with
$h^{\otimes n}$. Bessel's inequality gives $\alpha(X^n)\le t^n$.
The infimum of such $t>0$ is the Lov\'asz number $\vartheta(X)$.

Put $c=\cos(\pi/r)$ and let $A$ be the adjacency matrix of $C_r$.
The matrix $P=I+A/(2c)$ is positive semidefinite. Indeed, the Fourier
vectors $(e^{2\pi\mathrm i jk/r})_{j=0}^{r-1}$ give eigenvalues
$1+\cos(2\pi k/r)/c\ge0$ for $0\le k<r$, since $r$ is odd.
Take unit vectors with Gram matrix $P$ and let $h$ be their normalized sum.
Each row sums to $1+1/c$,
so the sum of the vectors has squared norm $r(1+1/c)$ and the
squared overlaps with $h$ are $(1+1/c)/r$. Consequently
\begin{equation}\label{eq:cycles}
             \Theta(C_r)\le\vartheta(C_r)
               \le\frac{rc}{1+c}<\frac r2 .
\end{equation}
For $r=5$, summing the fifth roots of unity gives
$1+2\cos(2\pi/5)-2c=0$. Substituting $2c^2-1$ for $\cos(2\pi/5)$
gives $c=(1+\sqrt5)/4$ and the upper bound $\sqrt5$.
Shannon's five words $(i,2i)$ over $\mathbb Z/5\mathbb Z$
\cite[Fig.~2 and accompanying example]{Shannon} are independent in
$C_5^2$. A difference of $\pm2$ distinguishes the first letters and
a difference of $\pm1$ gives $\pm2$ in the second position. This proves
$\Theta(C_5)=\sqrt5$ and hence the
ratio $(5/2)/\sqrt5=\sqrt5/2$.
\end{proof}

In particular $\vartheta(G)<\kappa(G)$ suffices for failure. For
$C_7$, \eqref{eq:cycles} gives
\[
      \frac{\kappa(C_7)}{\Theta(C_7)}
         \ge \frac{1+\cos(\pi/7)}{2\cos(\pi/7)}
         =1.054958\ldots .
\]
In the other direction, $\alpha(G)=\kappa(G)$ suffices for equality
since $\alpha\le\Theta\le\kappa$. This includes every perfect graph,
one in which every induced subgraph admits a proper coloring with as
many colors as its largest clique has vertices.

Here is Lov\'asz's replication argument \cite{Replication}. Add a
twin of a vertex $x$, adjacent to $x$ and all its neighbors. This
preserves perfection. In an induced
subgraph containing both twins let $k$ be the clique number before
duplication. If some $k$-clique contains $x$, give the twin a new
color. Otherwise the color class of $x$ in a $k$-coloring meets every
$k$-clique away from $x$. Removing this class after duplication leaves
an induced subgraph of the original graph up to renaming the twin,
with clique number at most $k-1$. This gives a $k$-coloring. Now
replace each $x$ by a clique of $\lfloor q w_x\rfloor$ twins, deleting
zero parts, for any feasible packing and positive integer $q$. Every
clique has size at most $q$, so at most $q$ color classes of size at
most $\alpha(G)$ cover the vertices. Divide by $q$ and let $q$ grow.
This proves $\kappa(G)\le\alpha(G)$.

The same condition $\Theta(G)=\kappa(G)$ appears in a different
question. Chen et al.\ \cite[Sections~25--27]{Chen} put
\[
       \Lambda(G)=\sup_{Z\ne\varnothing}
                         \frac{\Theta(G\bp Z)}{\Theta(Z)}
\]
and call $G$ universal if $\Theta(G\bp Z)=\Theta(G)\Theta(Z)$ for
every nonempty $Z$. Product codes give the lower bound in this
identity, so universality means $\Lambda(G)=\Theta(G)$. Choosing a
minimizer at $Z$ gives $\Theta(G\bp Z)\le\kappa(G)\Theta(Z)$.
Thus $\Theta(G)=\kappa(G)$ implies universality.

Lavi and Sason \cite[Section~8, Question~4]{LS} asked for the
converse. Chen et al.\ \cite[Theorem~27.2]{Chen} show that the
converse for all graphs is equivalent to $\Lambda(G)=\kappa(G)$
for all $G$, a question of Ac\'{\i}n et al.\ \cite[p.~12 of the preprint]{ADRSW}.
Chen et al.\ \cite[Theorem~26.1]{Chen} obtain this last equality
for odd cycles. Their equivalences leave the general
question open. Corollary~\ref{cor:criterion} tests every spectral point
on lexicographic products.

\subsection{Finite witnesses and amplification}
For the half-unit packing of $C_5$ we have $D=3/2$ and $d=2$.
At $m=2^{24}$ and $p=5/4$, the loss in \eqref{eq:loss} satisfies
\[
 L_p^5=\frac32\left(\frac{33}{32}\right)^4,\qquad
 \left(\frac54\right)^5-L_p^{10}
             =\frac{764095235831}{2^{42}}>0 .
\]
Thus $L_p<\sqrt5/2$ and \eqref{eq:finite} gives a point $f$ with
\begin{equation}\label{eq:strict}
                     f(B_m(C_5))<m f(C_5).
\end{equation}
Although \eqref{eq:counts} holds, the spectral ratio for the two
$n$th powers is $(mf(C_5)/f(B_m(C_5)))^n$, exponential in $n$.

The same estimate works at $m=2^{22}$ with $p=4/3$. Since
$160^3<2^{22}$,
\[
             L_p^4<\frac32\left(\frac{81}{80}\right)^3
                  =\frac{1594323}{1024000}<\frac{25}{16}.
\]
Fix a point $f$ witnessing \eqref{eq:strict} at $m=2^{22}$.
Since $B_2(B_a(C_5))\cong B_{2a}(C_5)$, equality at all $22$
doublings from $C_5$ would contradict \eqref{eq:strict}.
Thus $f(B_2(X))<2f(X)$ for some $X=B_{2^i}(C_5)$, $0\le i<22$.

\begin{proposition}\label{prop:amplification}
There exists $f\in\SpecG$ for which $f(X)f(H)/f(X\circ H)$ is
unbounded over nonempty $X$ and nonempty edgeless $H$.
\end{proposition}
\begin{proof}
Fix $G=C_5$, $m$ and $f$ as in \eqref{eq:strict}. Splitting a tag
into $k$ base-$m$ digits gives
$B_{m^k}(G^k)\pre B_m(G)^k$. Distinguishable outer words retain a
distinguishing position, and two distinct tags over the same word
differ in a digit. Thus
\[
 \frac{m^k f(G^k)}{f(B_{m^k}(G^k))}
    \ge \left(\frac{m f(G)}{f(B_m(G))}\right)^k
    \longrightarrow\infty .\qedhere
\]
\end{proof}

\subsection{The fractional construction}
We work in Fritz's convention for the rest of this section.
A semiring family $(T_j)_{j\ge0}$ consists of graphs, possibly
infinite, with $T_0=\varnothing$, $T_1\ne\varnothing$ and
$T_i+T_j\to T_{i+j}$, $T_i*T_j\to T_{ij}$. For a vertex set $S$ in
$T_j$ let $S^\perp$ be its common neighbors. The family is
\emph{linear-like} if each $S=S^{\perp\perp}$ induces a graph
of finite clique number $r$ admitting homomorphisms to and from $T_r$ \cite[Definitions~4.1, 4.5
and~4.6]{Fritz}. By \cite[Lemma~3.5 and Definition~4.3]{Fritz},
the fractional invariant on nonempty finite $A$ is
\[
       \eta_T(A)=\inf\{j/e:A\ltimes K_e\to T_j,\ j,e\ge1\}.
\]
Such a map assigns an $e$-clique to each vertex, with all
cross edges between cliques assigned to adjacent vertices. Fritz \cite[Proposition~4.13 and
Theorem~4.15(c)]{Fritz} proves that for a linear-like family the
map $X\mapsto\eta_T(\overline X)$, extended by zero at the empty
graph, is a spectral point and is multiplicative under lexicographic
products. He credits Chris Cox for the latter argument. Only the special case of a complete inner
graph is needed here.

\begin{proof}[Proof of Corollary~\ref{cor:fritz}]
Given $A\ltimes K_e\to T_j$, split $me$ labels into $m$ groups
of size $e$ and use the given map in separate copies of $T_j$.
Their join supplies all cross edges and maps to $T_{mj}$.
This gives $A\ltimes K_{me}\to T_{mj}$ at the same ratio. Hence
restricting the infimum to denominators divisible by $m$ leaves it
unchanged. Since $(A\ltimes K_m)\ltimes K_e\cong A\ltimes K_{me}$,
\[
   \eta_T(A\ltimes K_m)
     =m\inf\{j/(me):A\ltimes K_{me}\to T_j,\ j,e\ge1\}
     =m\eta_T(A).
\]
For fixed $A,m$ this identity defines a closed set in the topology
of pointwise convergence. The invariant $A\mapsto f(\overline A)$
from \eqref{eq:strict} lies outside it for $A=\overline{C_5}$.
\end{proof}

\section{The cost of zero-error simulation}\label{sec:rate}

Suppose an encoder maps words of $X^n$ to words of $Y^n$ with
the requirement that every distinguishable pair remain distinguishable.
A noiseless side message with $c$ possible values makes the target
$cY^n$. The task depends only on confusability and places no condition
on output probabilities. For nonempty $X,Y$ define
\[
 c_n(X,Y)=\min\{c\in\mathbb Z_{\ge1}: X^n\pre cY^n\},\qquad
 E(X,Y)=\lim_{n\to\infty}\frac{\log_2 c_n(X,Y)}{n}.
\]
The minimum is finite since the side message can specify the whole
word. Rounding its bit length up costs at most one bit per block.

\begin{proposition}\label{prop:rate}
The limit exists and is given by
\begin{equation}\label{eq:rate}
             E(X,Y)=\log_2\max\{1,\rho(X,Y)\}.
\end{equation}
\end{proposition}

The formula is a consequence of spectral duality
\cite[Theorem~3.22]{WZ}. The relative cost in
\cite[Corollary~3.23]{WZ} varies the number of target uses and
involves a ratio of logarithms. Here the number of uses of $Y$ is
fixed at $n$ and the side message costs the logarithm of a ratio,
with a lower bound of zero. The scaling in
\eqref{eq:catalyst} allows $b$ input copies, whereas the simulation
starts with just one. Grouping copies at each step controls the
rounding cost even when $a<b$.

\begin{proof}
Monotonicity gives $c_n(X,Y)\ge (f(X)/f(Y))^n$ for every $f$,
as well as $c_n(X,Y)\ge1$ by definition. Conversely, fix
$b(X\bp Z)\pre a(Y\bp Z)$ with $Z\ne\varnothing$. Start with
$X^n\pre X^n\bp Z$. After $i$ conversions allow $t_i$ copies of
$X^{n-i}\bp Y^i\bp Z$, starting at $t_0=1$. Include these copies in
$b\lceil t_i/b\rceil$ copies and use the comparison once in each
group of $b$. This gives
\[
           t_{i+1}=a\lceil t_i/b\rceil\le (a/b)t_i+a .
\]
Writing $u=\max\{1,a/b\}$, induction gives $t_i\le(1+ia)u^i$.
Replacing the final $Z$ by $I_{\abs Z}$ now gives
$c_n(X,Y)\le\abs Z(1+na)u^n$. Taking the upper limit of the
normalized logarithms and then the infimum in \eqref{eq:catalyst}
matches the lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
The identity gives $B_m(G)\pre mG$, and the same map works
coordinatewise at every block length. In the other direction
$\rho(mG,B_m(G))=R_m(G,G)\ge1$. Apply \eqref{eq:rate} and
Theorem~\ref{thm:ratio}.
\end{proof}

For the pentagon the limiting cost is
$\log_2(\sqrt5/2)=0.16096\ldots$ bits per use, despite
\eqref{eq:counts}. For these pairs any $f$ strict at one tag size already gives a positive
asymptotic lower bound, by the subadditivity argument below.
A different sequence makes the lower bounds from every fixed finite
list tend to zero. Give each vertex a growing number of tags before
comparing the two ways to add more.

\begin{proposition}\label{prop:pointwise}
Fix $G\ne\varnothing$. For $\ell\ge1$ put
$X_\ell=2^\ell B_\ell(G)$ and $Y_\ell=B_{\ell 2^\ell}(G)$. Then
\[
 \lim_{\ell\to\infty}\frac{f(X_\ell)}{f(Y_\ell)}=1
       \quad(f\in\SpecG),\qquad
 \lim_{\ell\to\infty}\rho(X_\ell,Y_\ell)
       =\frac{\kappa(G)}{\Theta(G)} .
\]
In particular $E(X_\ell,Y_\ell)\to\log_2(\kappa(G)/\Theta(G))$.
When $\kappa(G)>\Theta(G)$ this limit is positive, although the largest
rate lower bound from any fixed nonempty finite list tends to zero.
\end{proposition}
\begin{proof}
Fix $f$. The sequence $a_j=f(B_j(G))$ is subadditive, since
deleting edges between two groups of tags gives
$B_{j+k}(G)\pre B_j(G)+B_k(G)$. Writing $j$ as a multiple of a fixed
block length plus a bounded remainder gives
$a_j/j\to\inf_{k\ge1}a_k/k\ge\Theta(G)>0$ by
\eqref{eq:sandwich}. The first
ratio is the quotient of two such normalized terms at indices $\ell$
and $\ell 2^\ell$. Convergence is uniform on a finite list. In
comparison, if $a_k<kf(G)$ for some $k$, then
$jf(G)/a_j$ tends to a number at least $kf(G)/a_k>1$.

For the maximum take $F=B_\ell(G)$, $m=\ell 2^\ell$ and
$p=1+1/\sqrt\ell$ in \eqref{eq:finite}.
Repeating an optimal packing over all tags shows
$\kappa(F)\ge\ell\kappa(G)$, since a clique uses at most one tag
per outer letter and projects to a clique. Restriction to each fixed
tag gives the reverse inequality. For this packing
$1\le D\le\ell\kappa(G)$, since an optimal packing has a tight clique
(otherwise it can be scaled up) and that clique lies in a closed
neighborhood. Thus
\[
    0\le (1-1/p)\ln D\le\frac{\ln(\ell\kappa(G))}{\sqrt\ell},
           \qquad m^{1-p}\le 2^{-\sqrt\ell}.
\]
Both bounds tend to zero, so $L_p\to1$. Now
$\rho(X_\ell,Y_\ell)=R_m(F,G)/\ell$ and \eqref{eq:finite} squeezes
it between $\kappa(G)/(\Theta(G)L_p)$ and $\kappa(G)/\Theta(G)$.
Apply Proposition~\ref{prop:rate}.
\end{proof}

\section{Minimal spectral points}\label{sec:minimal}

For every nonempty graph a minimal point attains the minimum
in \eqref{eq:capacity}. Indeed, for $f\in\SpecG$ the set of points below $f$ is
nonempty and compact. Enumerate the finite graph types and successively
minimize each coordinate on the compact set of previous minimizers.
Any point in the nested intersection is minimal, since a point below
it must agree at each successive minimum. Starting with a minimizer
at a given graph preserves its value there.

\subsection{Testing with an auxiliary graph}
Write $\MinG$ for the minimal points. The capacity ratio considered
in \cite[Corollary~2]{AGT} admits a formula parallel to
\eqref{eq:catalyst}, with only $\MinG$ on the spectral side. The
reason is that a minimal point can be separated from a compact set of
other points by increasing the cost of one auxiliary graph at all
those points. Different graph coordinates may be needed for different
points. Powers amplify the differences and disjoint union combines
the tests.

\begin{proposition}\label{prop:aux}
For nonempty graphs $U,V$,
\begin{equation}\label{eq:aux}
 \sup_{Z\ne\varnothing}\frac{\Theta(U\bp Z)}{\Theta(V\bp Z)}
          =\sup_{g\in\MinG}\frac{g(U)}{g(V)} .
\end{equation}
In particular $\Lambda(U)=\sup_{g\in\MinG}g(U)$.
\end{proposition}
\begin{proof}
For fixed $Z$ take a minimal $g$ attaining $\Theta(V\bp Z)$. Bounding
the numerator by $g(U)g(Z)$ gives the upper bound.

Conversely, fix $g\in\MinG$ and $0<\lambda<g(U)/g(V)$. Consider
the compact set
\[
            K=\{h\in\SpecG:h(U)\le\lambda h(V)\}.
\]
If $K$ is empty, a minimizer at $U$ gives $\Theta(U)>\lambda\Theta(V)$.
Otherwise no $h\in K$ lies below $g$, so each satisfies $h(A)>g(A)$
on some nonempty graph $A$. Choose $A_1,\ldots,A_s$ by taking a finite subcover of these open
conditions. On $K$ the continuous function $h\mapsto\max_i h(A_i)/g(A_i)$
has minimum greater than one. Choose $\delta>0$ with $1+\delta$
below that minimum.

For a positive integer $r$ take $L=\max_i g(A_i)^r$ and set
\[
       c_i=\left\lceil L/g(A_i)^r\right\rceil,\qquad
       Z=\sum_{i=1}^s c_i A_i^r .
\]
Each summand has $g$-value between $L$ and $2L$. Thus $g(Z)\le2sL$.
For each $h\in K$ some $i$ gives $h(A_i)>(1+\delta)g(A_i)$, so
$h(Z)>(1+\delta)^r L$. Choose $r$ so
large that $(1+\delta)^r>2s\lambda g(V)$. For $h\in K$ we obtain
\[
       h(U\bp Z)\ge h(Z)>\lambda g(V)g(Z)
                                  \ge\lambda\Theta(V\bp Z).
\]
For $h\notin K$ we already have
$h(U\bp Z)>\lambda h(V\bp Z)\ge\lambda\Theta(V\bp Z)$.
Taking an actual minimizer at $U\bp Z$ gives the strict capacity
inequality. Let $\lambda$ increase to $g(U)/g(V)$ and take the
supremum over minimal $g$. The last assertion takes $V=1$.
\end{proof}

Thus $G$ is universal precisely when $g(G)=\Theta(G)$ for every
minimal $g$. Corollary~\ref{cor:criterion} requires this of \emph{every} point.
In fact the assertion $\Lambda=\kappa$ on all graphs is equivalent
to $\kappa$ lying in the pointwise closure of $\MinG$. One direction
is evaluation in \eqref{eq:aux}. Conversely, suppose $\Lambda=\kappa$ and take any finite
list of nonempty graphs $G_1,\ldots,G_s$. By \eqref{eq:aux} applied to
their disjoint union, there is a minimal $g$ within $\varepsilon$
of $\kappa$ on this sum. Since $\sum_i(\kappa(G_i)-g(G_i))<\varepsilon$ and every
summand is nonnegative, $g$ approximates $\kappa$ within
$\varepsilon$ on the whole list.

\subsection{A delay of one block}
Vrana \cite[Section~4.4]{Vrana} observed that \eqref{eq:question}
for all points would imply equality of the two product capacities.
Kripner et al.\ \cite[Lemma~3.1 and Theorems~3.2, 4.2]{Delay}
proved the capacity equality directly, answering Sason's question
\cite[Section~6, eq.~(145)]{Sason} whether both
orders of the lexicographic product can have strictly smaller capacity
than the strong product. We give their code here.
A distinction in the inner word can be lost when the corresponding
outer letters are adjacent. At the first differing information block
the preceding outer words agree in every position. Pairing with
those words protects the inner distinction.

\begin{lemma}[Kripner et al.]\label{lem:delay}
For all nonempty $X,Y,Z$,
\[
       \Theta\bigl((X\bp Y)\bp Z\bigr)
                 =\Theta\bigl((X\circ Y)\bp Z\bigr).
\]
\end{lemma}
\begin{proof}
First omit $Z$. Let $\mathcal C$ be an independent set in
$(X\bp Y)^n$. Write $k$ successive members of $\mathcal C$ as
$(x_j,y_j)$, with each component a word of length $n$. Fix common
boundary words $x_0,y_{k+1}$. Send the $k+1$ blocks
\[
           (x_0,y_1),\ (x_1,y_2),\ \ldots,\ (x_k,y_{k+1})
\]
in $(X\circ Y)^{n(k+1)}$, pairing coordinates within blocks.
Figure~\ref{fig:delay} shows where to compare two messages.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,x=1.74cm,y=.75cm]
 \node at (.5,2.42) {sent block $j$};
 \node at (3.1,2.42) {sent block $j+1$};
 \draw (-.47,1.98)--(1.47,1.98) (2.13,1.98)--(4.07,1.98);
 \fill[black!9] (-.44,-.36) rectangle (.44,1.70);
 \foreach \i/\a/\b in {0/{x_{j-1}}/{x'_{j-1}},1/{y_j}/{y'_j},
                       2.6/{x_j}/{x'_j},3.6/{y_{j+1}}/{y'_{j+1}}}{
   \node at (\i,1.32) {$\a$};
   \node at (\i,0) {$\b$};
 }
 \node[anchor=east] at (-.78,1.32) {first message};
 \node[anchor=east] at (-.78,0) {second message};
 \node at (0,.66) {$=$};
 \foreach \i in {1,2.6}{
    \draw[semithick] (\i-.4,-.36) rectangle (\i+.4,1.70);
    \draw[densely dotted] (\i,.48)--(\i,.88);
 }
 \node at (0,-.88) {equal};
 \node at (1,-.88) {test in $Y^n$};
 \node at (2.6,-.88) {test in $X^n$};
 \foreach \j in {0,1.32}{
   \node at (1.8,\j) {$\mid$};
   \node at (4.46,\j) {$\cdots$};
 }
\end{tikzpicture}
\caption{At the first differing input block $j$, at least one outlined
pair distinguishes the messages. The shaded pair agrees,
so the inner test in sent block $j$ is effective. The outer test
in block $j+1$ is independent of the last column.}
\label{fig:delay}
\end{figure}

Let $j$ be the first index where the selected codewords differ.
If the two $x_j$ words are distinguishable, a coordinate in sent
block $j+1$ distinguishes the messages. Otherwise the two $y_j$
words must be distinguishable since $\mathcal C$ is independent.
They occur in block $j$ under identical $x_{j-1}$, including when
$j=1$. Hence
\[
 \Theta(X\circ Y)\ge
 \alpha\bigl((X\circ Y)^{n(k+1)}\bigr)^{1/(n(k+1))}
       \ge\abs{\mathcal C}^{k/(n(k+1))}.
\]
Letting $k\to\infty$ gives $\abs{\mathcal C}^{1/n}$ as a lower
bound. Optimize over $\mathcal C,n$ and use $X\circ Y\pre X\bp Y$
for the reverse bound.

For the auxiliary factor, regroup coordinates to obtain
\[
       (X\bp Z)\circ Y\pre (X\circ Y)\bp Z
                         \pre (X\bp Z)\bp Y .
\]
For the first comparison, distinguishable outer pairs remain so
in $X$ or $Z$, and equal outer pairs leave the $Y$ distinction
intact. The endpoints have equal capacity by the case just proved.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:minimal}]
Apply \eqref{eq:aux} with $U=X\bp Y$ and $V=X\circ Y$ for nonempty
$X,Y$. Lemma~\ref{lem:delay} makes the left side one. Hence every
minimal $g$ satisfies $g(X\bp Y)\le g(X\circ Y)$, and the opposite
inequality is \eqref{eq:sandwich}. Empty factors give zero. For any
$f$ choose a minimal $g\le f$ once and for all. Then
$g(X\bp Y)=g(X\circ Y)\le f(X\circ Y)$ for every pair.
\end{proof}

\section{Open problems}

Can one give an explicit spectral point violating
\eqref{eq:question}? Even for the pentagon, what is the least $m$
for which \eqref{eq:strict} holds for some $f$? Does $m=2$ suffice
with the outer graph fixed at $C_5$?

Which points besides the minimal ones are multiplicative under
lexicographic products? The largest point $\kappa$ is one example.
Product packings are feasible on $G\circ H$, since each clique
projects to an outer clique and meets each fibre in a clique.
Lemma~\ref{lem:sandwich} gives equality.

Finally, Fritz \cite[Problem~6.8]{Fritz} asks whether every point
is monotone under fractional homomorphisms in his sense. In our
convention, does $B_m(X)\pre B_m(Y)$ for some $m\ge1$ imply
$f(X)\le f(Y)$ for every $f\in\SpecG$? As Fritz observed, a positive answer
to Roberson's question would
permit cancellation of $m$. Failure of that argument leaves the
implication open.

In fact the pair $mC_5,B_m(C_5)$ cannot itself witness failure of
this implication. For $m>1$ and any $e\ge1$ a comparison would require
\[
           mB_e(C_5)=B_e(mC_5)\pre B_{me}(C_5).
\]
If a witnessing map uses all five outer letters of the target,
preimages over adjacent letters must lie in the same source copy.
Connectivity then puts the entire source in one copy, which is
impossible. Otherwise the used letters lie in a four-vertex path.
Its vertices split into two edges, so the image is covered by $2me$
cliques, pairing equal tags along those edges. Their inverse images
would cover the source by $2me$ cliques. Half a unit per source
vertex is feasible and has mass $5me/2$, a contradiction.

\appendix
\section{Proof of spectral duality}\label{sec:duality}

For fixed nonempty $U,V$ denote the infimum in
\eqref{eq:catalyst} by $\tau$. We have $1/\abs V\le\tau\le\abs U$. The upper bound takes $Z=1$ and
uses \eqref{eq:size}. For the lower bound, each comparison gives
\[
           b\alpha(Z)\le b\alpha(U\bp Z)
                      \le a\alpha(V\bp Z)\le a\abs V\alpha(Z)
\]
by partitioning the last product by its $V$ coordinate. Every
$f\in\SpecG$ has $f(U)/f(V)\le\tau$ by cancellation.

Fix a rational $0<q<\tau$. We first impose only the linear
requirements on the desired invariant. A \emph{state} is a nonnegative
additive invariant $L$, monotone for $\pre$, with $L(1)=1$.
To force multiplication later we need the ratio constraint to survive
multiplication of both arguments by an arbitrary graph.

\begin{lemma}\label{lem:state}
There is a state $L$ with
\begin{equation}\label{eq:state}
               L(U\bp Z)\ge q L(V\bp Z)
                     \qquad(Z\ne\varnothing).
\end{equation}
\end{lemma}
\begin{proof}
Index coordinates by connected graph types, and let $[X]$ be the
finitely supported vector counting components of $X$ of each type.
Addition becomes vector addition and equality of vectors means
isomorphism. Consider the cone of finite nonnegative real combinations
of
\begin{equation}\label{eq:cone}
       [Y]-[X]\quad(X\pre Y),\qquad
       [U\bp Z]-q[V\bp Z]\quad(Z\ne\varnothing).
\end{equation}
We show that $-[1]$ is outside the cone. In a representation of this
vector one can take the generators used to be linearly independent.
Indeed, discard zero coefficients and subtract a multiple of a
dependence, choosing its sign to have a positive entry and increasing
the multiple until a coefficient first vanishes. Repeat. Independent
rational columns representing a rational vector have rational
coefficients by elimination.

Write $q=a/b$ with $a,b$ positive integers. Multiply the representation by a
positive integer $s$ clearing
all denominators and making each coefficient of the second kind a
multiple of $b$. Collecting disjoint unions would give
\[
       s[1]+[B]+b[U\bp Z]=[A]+a[V\bp Z],
                  \qquad s>0,\quad A\pre B ,
\]
where a coefficient $b h$ of the second kind contributes $h$ copies
of its auxiliary graph to $Z$. If $Z$ is empty then $I_s+B\cong A\pre B$,
contradicting additivity and monotonicity of $\alpha$. Otherwise
\[
       b(U\bp Z)+A\pre b(U\bp Z)+B
              \pre a(V\bp Z)+A .
\]
For $k$ groups, convert the first group of $b$ copies together
with $A$, then use the returned $A$ for the next group. Induction
gives $kb(U\bp Z)+A\pre ka(V\bp Z)+A$. Omit $A$ on the left
and use $A\pre\abs A(V\bp Z)$ on the right. Then
$\tau\le(ka+\abs A)/(kb)$ for every $k$, contradicting $q<\tau$.

Take any finite list of the constraints \eqref{eq:cone}. Include
the coordinate of $1$ and, for each connected type $T$ involved, add
the generators for $1\pre T\pre I_{\abs T}$. In this finite-dimensional
space the enlarged cone is closed. The elimination above expresses it
as a finite union of cones generated by independent sublists, each
closed in its span. Let $c$ be its nearest point to $-[1]$ and put
$v=c+[1]\ne0$. Minimizing squared distance along the segment from
$c$ to any cone point $z$ gives $\langle v,z-c\rangle\ge0$.
Taking $z=0,2c$ gives $\langle v,c\rangle=0$. Consequently
$\langle v,z\rangle\ge0$ on the cone and
$\langle v,[1]\rangle=\|v\|^2>0$. Normalize at $[1]$. The added
bounds put the functional's value on each $[T]$ in $[1,\abs T]$.

Extend unused connected coordinates by one. A diagonal subsequence
over increasing finite lists exhausting \eqref{eq:cone} converges on
every connected coordinate. Extend the limit additively over
components. Every constraint involves finitely many coordinates, so
the resulting state satisfies them all.
\end{proof}

\subsection*{Forcing multiplication}
Let $K$ be the nonempty compact convex set of states satisfying
\eqref{eq:state}. Compactness uses the bounds \eqref{eq:size} as
before. For each nonempty $T$ define the normalized translate
\[
                     (P_TL)(X)=\frac{L(T\bp X)}{L(T)} .
\]
A common fixed point of these maps is multiplicative. The reason
to seek an extreme point is that translation by $1+T$ produces a
convex combination of a state and its translate by $T$. To use this
identity at an extreme point we first need a preimage there.

Each $P_T$ is continuous and maps $K$ into itself by distributivity,
monotonicity and \eqref{eq:state} applied with $T\bp Z$. It takes
the segment from $L$ to $M$ onto the segment from $P_TL$ to $P_TM$.
Indeed the coefficient of $P_TL$ at $\lambda L+(1-\lambda)M$ is
\[
               \frac{\lambda L(T)}
                    {\lambda L(T)+(1-\lambda)M(T)},
\]
which runs from zero to one. The maps commute since $P_SP_T=P_{S\bp T}$.
Therefore
\[
                        K_*=\bigcap_{T\ne\varnothing}P_T K
\]
is compact, convex and nonempty. Every finite intersection contains
the image indexed by the product of its indices.

Each $P_T$ maps $K_*$ into itself by commutation, and is onto $K_*$.
Indeed, for $L\in K_*$ and a finite list of indices with product $S$,
write $L=P_{T\bp S}M$ with $M\in K$. Then $P_SM$ lies in every
listed image and maps to $L$ under $P_T$. Compactness of $K$ applied
to the closed images and the closed condition $P_T(\cdot)=L$ gives
a preimage in $K_*$.

Choose an extreme point $L$ of $K_*$ by successively maximizing its
coordinates in an enumeration of the graph types. The nested compact
sets of maximizers have a common point. In a nontrivial convex
decomposition of that point both terms must attain the first maximum,
then the second, and so on, hence agree everywhere. For any nonempty
$T$, surjectivity supplies $M\in K_*$ with
\[
 L=P_{1+T}M=\frac{1}{1+M(T)}M+
                       \frac{M(T)}{1+M(T)}P_TM .
\]
Both coefficients are positive, so $L=M=P_TM$. Thus
$L(T\bp X)=L(T)L(X)$ for all $T,X$, including the empty case.
We have a spectral point with $L(U)\ge qL(V)$ by taking $Z=1$.
Letting rational $q$ increase to $\tau$ and using compactness proves
\eqref{eq:catalyst}.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:duality}]
Since $I_{\alpha(U^n)}\pre U^n$, every spectral point is at least
$\Theta(U)$ on $U$. Conversely apply \eqref{eq:catalyst} to $1,U$.
Any comparison $bZ\pre a(U\bp Z)$ gives
$b^n\le\abs Z a^n\alpha(U^n)$ by Lemma~\ref{lem:reuse}.
Taking roots and letting $n$ grow yields $a/b\ge1/\Theta(U)$.
Thus $\max_f 1/f(U)\ge1/\Theta(U)$, proving \eqref{eq:capacity}.
\end{proof}

\end{document}